\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{153E56}
\definecolor{accent}{HTML}{006568}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent]{hyperref}
\hypersetup{pdftitle={Building binary heaps with fewer comparisons on average},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\title{\bfseries\color{ink}Building binary heaps with fewer\\comparisons on average}
\author{Christopher D. Long}
\date{December 8, 2026}
\begin{document}
\maketitle
\begin{abstract}
McDiarmid and Reed conjectured that their algorithm minimizes the expected
number of comparisons needed to build a binary heap. On a uniform permutation
of distinct keys we reduce the limiting mean from $1.5212879032\ldots$
to $1.5196098790\ldots$ comparisons per key. We test the incoming key against one leaf before deciding whether to compare the two leaves. An insertion high on the search path can
then leave two leaves unordered. We charge the lost information at the first
later visit to that pair. Changing only merges of 63 keys already saves at
least $1/2604$ comparisons per key in the limit. A recurrence for the first
visit gives the sharper constant and determines the optimal schedule among policies choosing between the two merge rules.
\end{abstract}

\section{The comparison problem}

The input consists of $n$ distinct keys in uniformly random order. An
algorithm may compare keys adaptively and must permute them into a binary
max-heap on the complete tree, with the last level filled from the left.
We count key comparisons through completion of the heap. Reversing all
comparisons gives the corresponding min-heap results.

In Floyd's bottom-up construction \cite{Floyd}, a merge combines two
already constructed heaps with a new root key. McDiarmid and Reed
\cite[pp.~354--356]{MR} first follow larger children to a leaf, then search
back up to insert the key. Remembering earlier comparisons between siblings
reduces the mean cost per key from about $1.64927$ to about $1.52129$.
They conjectured optimality of the latter algorithm
\cite[pp.~352 and 365]{MR}. We call it MR.

\begin{theorem}\label{thm:main}
Write $\alpha$ for the limiting mean number of comparisons per key of MR.
For uniformly permuted distinct keys there is a deterministic heap builder
whose expected cost is at most $(\alpha-1/2604)n+O(\log^2 n)$. A second
builder has expected cost $\beta n+O(\log^2 n)$, where
\[
  1.519609879019649 < \beta < 1.519609879019654 .
\]
Both take linear worst-case time and use $O(n)$ auxiliary bits in addition
to a constant number of indices and temporary keys.
\end{theorem}

Thus the expected-cost conjecture fails even for the leading term.
The delayed test sometimes costs an extra comparison. When the key belongs higher up, it saves a comparison
whose result might never be needed.

Carlsson and Chen \cite[p.~254]{CC} reported an average upper bound of
$1.5n$ for a different construction. Li and Reed
\cite[\S2, Theorem~1]{LR} identified a conditioning problem and showed
that even the proposed recurrence, including the initial comparisons,
yields a coefficient of at least $43/28$. Our argument conditions on the
full comparison history at each merge. Worst-case comparison bounds,
including the $1.625n+o(n)$ constructions of Gonnet and Munro
\cite[Theorem~5]{GM} and Edelkamp, Elmasry and Katajainen
\cite[p.~657]{EEK}, address a different objective.

Section~\ref{sec:single} completes the counterexample using just one
merge height. Sections~\ref{sec:returns} and~\ref{sec:coefficient}
give a short bound below $1.52$ and then the numerical interval.
Section~\ref{sec:choice} treats the choice between the two tests.

\section{How comparisons survive a merge}\label{sec:law}

A perfect tree of height $h$ has $M_h=2^{h+1}-1$ keys, with height
measured in edges. Process proper subtrees before their parents in a
fixed order. At each internal position keep a \emph{direction}, either
unknown or pointing to the child with larger key. For the last pair of
leaves we also use the term \emph{flag} for the indicator that this
direction is known.

\subsection{The ordinary merge}

Set the root key $x$ aside. Starting at the vacancy, follow the larger
child at each step, comparing the children only if their direction is
unknown. Let $y_1>\cdots>y_h$ be the chosen keys, still indexed by their
old depths. Scan them from $y_h$ upwards until finding a key larger than
$x$ or exhausting the list. If $d$ of the $y_i$ exceed $x$, move
$y_1,\ldots,y_d$ up one edge each and put $x$ in the vacancy at depth $d$.
Erase the first $d$ directions on the path and retain all the others.

We record the conditional version of the colored-heap argument of
McDiarmid and Reed \cite[Observations~1, 2 and 6, Lemma~3]{MR}.
A comparison transcript specifies a partial order on the input keys.
The conditional distribution is uniform on its linear extensions.

\begin{lemma}\label{lem:law}
Suppose the partial order before a merge consists exactly of the two
child heap orders, the recorded sibling orders and their consequences,
with $x$ free. Each unknown direction encountered on the descent is
conditionally fair. Given the history through the full descent, the
ordinary insertion depth $D$ satisfies
\begin{equation}\label{eq:depth}
 \Pr(D=d)=2^d/M_h,\qquad 0\le d\le h .
\end{equation}
On each branch the resulting partial order consists exactly of the
output heap and its retained directions, including transitive consequences.
\end{lemma}

\begin{proof}
For an unknown sibling pair, fix the relative orders within its two
subtrees. The two roots have no sibling edge between them. Whenever their parent
is present in the partial order, all keys in their union have the same
external predecessors in descending order, namely the parent and its
predecessors. They have no external successors. At the initial comparison
the two heaps are unrelated and the new key is free.
The two equal-sized orders therefore interleave
uniformly, and either can supply the first key with probability $1/2$.
Consequently prescribing each further sibling direction halves the
number of extensions.

After exposure let $L$ be the total number of recorded directions,
including those just learned. For a given $d$ the comparisons place $x$
in one gap of the chain. Each of the first $d$ winners becomes a parent
of its former sibling. Each later path winner stays above its sibling
in the recorded order. Conversely, the new heap and surviving directions
recover the chain with $x$ inserted and every comparison with a side
root. All other inequalities within the off-path subtrees persist.
This proves equality of the partial orders. For each $d$ there is one
fixed output labeling on this branch, with $L-d$ directions. If the
plain heap on this shape has $e_h$ extensions, the branch has
$e_h 2^{d-L}$. Normalization gives \eqref{eq:depth}.
\end{proof}

\subsection{The delayed test}

At height $h\ge2$ stop the descent at $c=y_{h-1}$, the parent of
leaves $a,b$, naming the left leaf $a$. The merge is \emph{eligible}
if their order is unknown. On an eligible merge the following alternative
can be chosen before testing $x$.
\begin{enumerate}
\item Compare $x$ with $a$. If $x<a$, compare $a$ with $b$ and finish
with the bottom triple as described below.
\item If $x>a$, compare $x$ with $c$. If $x<c$, compare $x$ with $b$
and finish with the bottom triple.
\item If $x>c$, continue the ordinary upward search starting with
$y_{h-2}$, or finish at the root if the list is empty. Leave $a,b$
in place with their order unknown.
\end{enumerate}
In the first two cases shift the chain through $c$ up by one edge.
At the old position of $c$ put the maximum of $x,a,b$ and put the
other two at its children, for example in their original relative array
order. Record their order if the comparisons determine it. Erase the
first $h-1$ path directions. In the third case apply the ordinary
prefix shift and erasures. Every ineligible merge uses MR.

\begin{lemma}\label{lem:delay}
The delayed merge preserves the exact partial-order description of
Lemma~\ref{lem:law}. Given the history at eligibility, its immediate
expected saving relative to MR on that state is
\begin{equation}\label{eq:gain}
 s_h=\frac{2^{h-2}-1}{M_h}.
\end{equation}
Both actions admit the same random symbol $D$ with law
\eqref{eq:depth}. They erase the first $\min(D,h-1)$ directions above
the leaf pair. The ordinary output flag is $\mathbf{1}_{\{D<h\}}$,
and the delayed output flag is $\mathbf{1}_{\{D=h-1\}}$.
\end{lemma}

\begin{proof}
Expose the final direction hypothetically under MR. The event $x>c$
corresponds to $D\le h-2$ and has probability $(2^{h-1}-1)/M_h$.
On this event MR compares $a,b$, then $x$ with their maximum, then
$x$ with $c$. The delayed test saves one comparison. The answer $x>a$
already follows from $x>c>a$. The two possible orders of $a,b$ split
the branch into exactly the ordinary branches. Use the ordinary depth
as the symbol.

Conditional on $x<c$, the keys $x,a,b$ are exchangeable. Each is
constrained only to lie below $c$ and those keys known to exceed $c$.
Both procedures run a tournament of three, with $x$ entering last for
MR and $b$ entering last for delay. The losers are ordered exactly when
the last entrant wins, with probability $1/3$. Otherwise the winner
dominates two incomparable losers. Each actual branch certifies $c>x$
directly or by transitivity. All remaining relations follow from the
shifted heap and these tournament relations, and conversely they recover
all answers. Set $D=h-1$ when the losers are ordered and $D=h$ otherwise.
The two symbol probabilities agree with \eqref{eq:depth}, even though
the symbol can differ from the physical depth of $x$.

Counting from the decision point, MR spends two comparisons plus a third
when $x$ wins. Delay spends two plus a third when $x>a$. The conditional
means are $7/3$ and $5/2$. Thus the saving is
$(2^{h-1}-1)/M_h-(1/6)(3\cdot 2^{h-1})/M_h=s_h$.
\end{proof}

\section{A counterexample using one height}\label{sec:single}

\subsection{How often the last comparison is available}

We need the ordinary probability $p_h$ of reaching an unknown last pair
in a height-$h$ merge, with the convention $p_1=1$. We give a short
derivation of the path law in \cite[Lemma~7, p.~362]{MR}. In this
calculation a state consists only of the directions, up to exchanges
of left and right with their entire subtrees.

\begin{lemma}\label{lem:eligible}
The number $I$ of known directions used by an ordinary height-$h$ merge
has distribution
\[
 \Pr(I=i)=\frac{2^{h-i-1}}{M_{h-1}},\qquad 0\le i<h .
\]
These directions form a suffix of the path. In particular
$p_h=2^{h-1}/M_{h-1}$.
\end{lemma}

\begin{proof}
A completed ordinary height-$k$ state can be generated by marking a
root-to-leaf path, erasing the first $D$ directions and pointing all
remaining directions along the path. The off-path subtrees have independent
ordinary states of their own heights, independent of $D$. Simultaneously,
a new descent through a completed state leaves independent ordinary
states on its off-path subtrees.

Both statements hold for height zero. For the first statement at height
$k$, the merge selects one of two independent completed children by a
fair choice independent of their states. Apply the second statement
inside the selected child and then Lemma~\ref{lem:law}. For a new descent,
if $D=0$ it follows the entire marked path. If $D>0$, then $D-1$ has
law \eqref{eq:depth} at height $k-1$. Thus the formerly selected child
again has an ordinary state by the first statement at height $k-1$,
independent of the other child. The new direction at the root is fair.
Apply the second statement at height $k-1$ in the newly selected child.
This proves the induction.

The first sibling direction in a height-$h$ merge is unknown. In the chosen
child of height $h-1$, a previous depth zero supplies $h-1$ known
directions. Otherwise the next direction is unknown and the remaining
count has the height-$(h-1)$ merge law. For $h\ge2$, these alternatives
have weights $1/M_{h-1}$ and $2M_{h-2}/M_{h-1}$, respectively.
Starting with $I=0$ at height one gives the formula and the suffix
property.
\end{proof}

The upward search has cost $\min(h,h-D+1)$. Summing over the two
marginal laws gives $\E I=1-h/M_{h-1}$ and expected upward cost
$2-(h+2)/M_h$. Thus the ordinary mean per key tends to
\begin{equation}\label{eq:alpha}
 \alpha=\sum_{h\ge1}2^{-h-1}
 \left(h+1+\frac{h}{M_{h-1}}-\frac{h+2}{M_h}\right)
 =1.5212879032\ldots ,
\end{equation}
as in \cite[p.~356]{MR}. Indeed a perfect tree of height $K$ has
$2^{K-h}$ merges at height $h$. Dividing by $M_K+1=2^{K+1}$ gives
the partial sum through $K$. The omitted tail is at most
$(K+4)2^{-K-1}$ by bounding the parentheses by $h+2$.

\subsection{Accounting for later visits}

Compare an ordinary construction with one that sometimes delays.
By Lemmas~\ref{lem:law} and~\ref{lem:delay}, the two processes can use
the same independent depth symbols at merges and the same streams of
fresh fair choices at unknown directions above the bottom pairs.
This couples their descents to the same leaf parents. A bottom direction
affects neither this routing nor the number of comparisons at an ordinary
merge once its flag and the symbol are given. Remaining branch information
for each copy may be sampled conditionally on these choices. Each copy
then has the correct law on its own transcripts. This coupling need not give both copies the same input permutation.

At every leaf pair the modified flag is at most the ordinary one.
Call a difference a \emph{discrepancy}. To price a visit, first apply
the ordinary cost formula to the modified input flags. This costs exactly
one extra comparison if there is an incoming discrepancy at the visited
pair. Then credit $s_h$ in conditional expectation if the modified copy
chooses delay, averaging before drawing the symbol. The visit consumes
any incoming discrepancy. A delay creates a new discrepancy precisely
for $D\le h-2$, even if it just consumed an older one. This proves the
following accounting rule.
\begin{quote}
Credit each delay its immediate mean saving. Charge it one comparison
if it creates a discrepancy and a later path visits the same leaf pair.
Only the first such return is charged.
\end{quote}

Suppose a delay occurs at height $h$ and has symbol $d\le h-2$.
The first $d$ directions on the route to the affected leaf parent are
now unknown. The other $h-1-d$ point along that route. An ancestor
$r$ levels above this block reaches the block with probability $2^{-r}$
and its chance of reaching the affected pair is at most $2^{-r-d}$.
Here the ancestor directions start unknown at their own merges.

For detail, fix the symbols at all subsequent merges. At a position
starting with an unknown direction, condition on the streams strictly
above it. These determine which visits arrive and when a used direction
will be erased. The choice on any specified visit therefore uses a
determinate entry of the position's independent fair stream, possibly
the same entry as on another visit. Applying this argument down the
route gives the factors $1/2$ at each initially unknown direction.
The argument conditions on the history at creation and permits any
dependence between successive visits.

A union bound over $r\ge1$ and averaging over $d$ bound the mean charge
per delay by
\begin{equation}\label{eq:union}
 \sum_{d=0}^{h-2}\frac{2^d}{M_h}\sum_{r\ge1}2^{-r-d}
 =\frac{h-1}{M_h}.
\end{equation}
At height five the immediate saving is $7/63$ and the charge at most
$4/63$. Changing this height alone, we encounter an eligible pair with
probability $p_5=16/31$. Each perfect tree with height at least five
therefore saves in expectation at least
\[
 (M_K+1)\frac{1}{64}\frac{16}{31}\frac{3}{63}
 =\frac{M_K+1}{2604}.
\]

\subsection{Arbitrary sizes and implementation}\label{sec:any}

For any fixed set of delay heights let $m_h$ be the mean cost of
a perfect height-$h$ root merge under that rule. There are
$\lfloor n/2^h\rfloor-\lfloor n/2^{h+1}\rfloor$ positions of height
$h$ in the complete tree. At most one of each height has a nonperfect
subtree, since the bottom level fills from the left. At each such
position merge by ordinary descent and upward search, ignoring cached
information and following a sole child for free. Each perfect subtree
receives a uniform relative input order. Thus, with $H=\lfloor\log_2 n\rfloor$
and $m_h=O(h)$, the mean is
\[
 \sum_{h=1}^H \big(n2^{-h-1}+O(1)\big)m_h+O(H^2)
 = n\sum_{h\ge1}2^{-h-1}m_h+O(\log^2 n).
\]
This uses the incomplete-level reduction of \cite[pp.~354--355]{MR}.
It transfers the preceding saving to all sizes.

Process the array indices in decreasing order. Two bits per internal
position suffice for the three direction states. A descent endpoint
encodes its route via repeated parent indices. Search upward and then
shift the required prefix by walking towards the root, carrying the
displaced key. A constant number of additional keys suffice for the
bottom triple. At index $i$ the leftmost and rightmost potential
descendants at depth $j$ have indices $2^ji$ and $2^j(i+1)-1$.
Checking successive levels against $n$ detects the height and whether
the subtree is perfect in time $O(1+h)$, using division of $n$ and
$n+1$ by powers of two to avoid large products. The sum of the heights is
$\sum_{h\ge1}\lfloor n/2^h\rfloor<n$, giving the asserted time bound.

\section{The first return to a leaf pair}\label{sec:returns}

For $j>h$ write $F_h(j)$ for the probability, given the history through
a decision to delay at height $h$, that a discrepancy is created and
the affected leaf parent is revisited by the end of the ancestor merge
of height $j$. Set $F_h(h)=0$ and $f_{hj}=F_h(j)-F_h(j-1)$. We will
see that these probabilities depend only on $h,j$.

\subsection{Counting visits to a route}

Imagine sampling \eqref{eq:depth} one level at a time. A descent starts
\emph{active}. At a position of height $k$ choose the direction first.
An active descent stops erasing with probability $1/M_k$, independently
of that choice. In that case retain the direction and continue
\emph{passively}, retaining all subsequent directions. Otherwise erase
the direction and continue actively in the chosen child. Indeed,
conditional on $D>0$, the remaining $D-1$ has the depth law for height
$k-1$. Only the directions above the leaf pairs matter for routing.

\begin{lemma}\label{lem:count}
For $m=0$ put $T_k(m)=0$. For $m>0$ let
\begin{equation}\label{eq:transition}
 T_k(m)\ \overset{\rm law}{=}\space{}
 \mathrm{Bernoulli}(1/2)+
 \mathrm{Binomial}\left(m-1,\frac{M_{k-1}}{M_k}\right)
\end{equation}
with independent summands. Starting at $q=0$, replace $q$ by
$T_k(q+1)$ successively for $k=j,j-1,\ldots,h+1$. Set $N_0=q$ and
$N_{d+1}=T_{h-d}(N_d)$ for $0\le d<h-2$. Use fresh randomness for
each transition. Then
\begin{equation}\label{eq:hit}
 F_h(j)=\frac{1}{M_h}\sum_{d=0}^{h-2}2^d\Pr(N_d>0).
\end{equation}
\end{lemma}

\begin{proof}
Fix the route to the leaf parent. To test for any hit by a given horizon,
delete every passive visit to a subtree that is followed by another visit
there. The passive visit records all directions on its path. The next
visit takes the very same path, as no intervening merge changes that
subtree. Deferring any fresh choices to the second visit gives the same
nonbottom directions after it and preserves the event of a hit. The
last visit can be treated as passive since its outgoing state is unused.
This reduction preserves existence of a hit. To recover first-return
probabilities we difference horizons only after computing each hit
probability.

Suppose a vertex of height $k$ with initially unknown direction receives
$m>0$ visits after reduction. The incoming visits depend only on
randomness above the vertex. In the first $m-1$ visits, each active
passage to a child erases the current direction and ends a run of visits
to that same child. The last visit ends the final run. Conditional on
the stop tests, the runs select children by independent fair choices.
Each run gives one effective visit to its child, since all but its last
passage are passive. Of the first $m-1$ visits, each ends a run with
probability $2M_{k-1}/M_k$. Each such run goes to the target child with
probability $1/2$. The final run adds a fair choice. This gives
\eqref{eq:transition}. All the resulting visits to the target child
except possibly the last are active, so the reduction iterates.

Each ancestor above the block contributes its own merge before
receiving visits from higher ancestors. This accounts for the added
one in $T_k(q+1)$. Inside the block the first $d$ erased directions
require $d$ further transitions without additions. On first entry
to the remaining suffix all directions still point to the target.
Thus a return occurs precisely when $N_d>0$ for a creation symbol
$d\le h-2$. Averaging proves \eqref{eq:hit}.
\end{proof}

\subsection{A five-term bound}

Replacing $M_{k-1}/M_k$ in \eqref{eq:transition} by $1/2$ increases
the count stochastically, and the new transition is monotone in $m$.
It independently retains each visit with probability $1/2$. In this
dominating process a merge $r$ levels above the block contributes
a surviving visit with probability $2^{-r-d}$, independently for each
$r$. Put $x=2^{-d}$. The first three terms of inclusion-exclusion give
\[
 \Pr(N_d>0)\le 1-\prod_{r\ge1}(1-x2^{-r})
 \le x-\frac{x^2}{3}+\frac{x^3}{21}.
\]
Indeed the elementary symmetric sums of degrees $1,2,3$ of the
weights $2^{-r}$ are $1,1/3,1/21$, by summing geometric series.
Consequently
\begin{equation}\label{eq:charge}
 F_h(j)\le U_h:=\frac{1}{M_h}\sum_{d=0}^{h-2}
 \left(1-\frac{2^{-d}}{3}+\frac{4^{-d}}{21}\right)
 <\frac{h-1}{M_h}.
\end{equation}
For $h\ge4$ this gives $s_h-U_h>0$, since $2^{h-2}\ge h$.
Let the second builder delay whenever eligible at every height
$h\ge4$. Its eligibility probability at each such height is at least
$p_h$ by the flag coupling. Counting just heights four through eight
therefore gives
\[
 \alpha-\beta\ \ge\ \sum_{h=4}^8\frac{p_h(s_h-U_h)}{2^{h+1}}
 =\frac{145382816945}{105905125638144}>0.001372 .
\]
The first 26 terms and tail bound of \eqref{eq:alpha} give
$\alpha<1.521288$, so $\beta<1.52$.

\section{The limiting coefficient}\label{sec:coefficient}

Let $a_j$ be the probability of delay at a height-$j$ merge under the
fixed threshold of four. Write $b_j$ for the probability that this merge
encounters an incoming discrepancy. The first-return calculation gives
\begin{equation}\label{eq:forward}
 b_j=\sum_{h=2}^{j-1}2^{j-h}a_h f_{hj},\qquad
 a_j=\begin{cases}
 0 & j<4,\\
 p_j+b_j & j\ge4 .
 \end{cases}
\end{equation}
Each incoming discrepancy has one creator, and a height-$j$ subtree
contains $2^{j-h}$ possible creators at height $h$. Lemma~\ref{lem:count}
applies conditionally to each delay. The ordinary unknown-flag event
and the discrepancy event are disjoint, and together they describe
eligibility. This proves both identities. The expected saving per key is
therefore
\begin{equation}\label{eq:saving}
 \alpha-\beta=\lim_{K\to\infty}S_K,\qquad
 S_K=\sum_{j=2}^K 2^{-j-1}(s_j a_j-b_j).
\end{equation}
Indeed $S_K$ is the total expected saving divided by $M_K+1$ for a
perfect height-$K$ tree. Since $0\le s_ja_j,b_j\le1$, the truncation
error is at most $2^{-K-1}$.

\paragraph{Reproducing the enclosure.}
The following finite arithmetic instructions specify the calculation,
including the rounding of probabilities. Write $[x]_-=\lfloor Qx\rfloor/Q$
and $[x]_+=\lceil Qx\rceil/Q$ with $Q=2^{128}$.

\begin{enumerate}
\item For each $4\le h<j\le48$, propagate the discrete masses in
Lemma~\ref{lem:count}, starting with mass one at zero. For $m>0$ the
transition probabilities are the coefficients of
\[
 \frac{1+z}{2}\left(\frac{M_k-M_{k-1}+M_{k-1}z}{M_k}\right)^{m-1}.
\]
For $m=0$ use the constant polynomial one. Round each coefficient
down, then round each product of input mass and rounded coefficient
down before adding it to the output bin. All sums here are exact.
\item At each $N_d$ with resulting masses $u_i$, use
$[\sum_{i>0}u_i,\,1-u_0]$ as the interval for $\Pr(N_d>0)$.
The masses underestimate the true masses componentwise by positivity.
In \eqref{eq:hit} use the corresponding endpoints and round the two
results outwards. Subtract opposite endpoints of successive $F_h$
intervals to enclose $f_{hj}$, clipping its lower endpoint at zero.
\item Starting at $j=4$, use ordinary interval operations in
\eqref{eq:forward}, computing $b_j$ exactly on the endpoints. Bound
$a_j$ by rounding $p_j$ and the endpoints of $b_j$ separately outwards
before adding. In \eqref{eq:saving} use the exact $s_j$, the resulting
interval for $a_j$ and opposite endpoints for $b_j$, without further
rounding.
\end{enumerate}

For intermediate checks, the left column below gives the truncation
height and the right gives $\lfloor 10^{18}S_K\rfloor$. Both endpoints
give the same integer in each row.
\begin{center}
\begin{tabular}{@{}rr@{\qquad}rr@{}}
\toprule
$K$ & $\lfloor 10^{18}S_K\rfloor$ & $K$ & $\lfloor 10^{18}S_K\rfloor$\\
\midrule
 5 & 1792114695340501 & 20 & 1678031538548944\\
 8 & 1706274780977196 & 32 & 1678024187107647\\
12 & 1679899397060333 & 48 & 1678024185312423\\
\bottomrule
\end{tabular}
\end{center}
Summing \eqref{eq:alpha} through $80$ and bounding the tail gives
\[
  1.521287903204964055<\alpha<1.521287903204964056 .
\]
Subtract the enclosure of $S_{48}$ and allow $2^{-49}$ on both sides.
This gives the interval for $\beta$ in Theorem~\ref{thm:main} and
completes its proof.

\section{Choosing between the two tests}\label{sec:choice}

The recurrence also explains the cutoff. Consider a perfect tree of
height $K$. At each eligible merge of height at least two, allow either
action, chosen using all answers so far and optional independent
randomness, before comparing the incoming key. Keep the stipulated
merge order, descent and record updates.

\begin{proposition}
For $K\ge5$, delaying exactly at eligible merges of height at least
four minimizes the expected cost among these policies.
\end{proposition}

\begin{proof}
For a general policy, average the probabilities $a_j,b_j$ over
height-$j$ merges. The first identity in \eqref{eq:forward} survives
this averaging, since every creator has one ancestor at height $j$ and
the return law is independent of the prior history. The second identity
becomes $0\le a_j\le p_j+b_j$. Formula \eqref{eq:saving} for the finite
normalized saving $S_K$ still holds.

Define backwards for $h=K,\ldots,2$
\[
 g_h=s_h-\sum_{j=h+1}^K f_{hj}(1-v_j),\qquad v_h=\max(0,g_h).
\]
Substituting the first identity in \eqref{eq:forward} gives
\[
 \sum_{h=2}^K 2^{-h-1} p_h v_h-S_K
 =\sum_{h=2}^K 2^{-h-1}
   \big((p_h+b_h-a_h)v_h+a_h(v_h-g_h)\big).
\]
Every summand on the right is nonnegative. Taking every opportunity
when $g_h>0$ and none when $g_h<0$ makes all of them zero.

By backwards induction $0\le v_h\le s_h<1/8$. For $h\ge4$,
\eqref{eq:charge} gives $g_h\ge s_h-U_h>0$. At height two $s_2=0$
and $f_{23}=1/14$, so $g_2<0$. At height three the transition gives
$F_3(5)=161/1860$. Indeed $N_0$ is the sum of independent
$\mathrm{Bernoulli}(1/2)$ and $\mathrm{Bernoulli}(15/62)$ variables,
and $N_1=T_3(N_0)$. Hence
$g_3\le1/15-(7/8)(161/1860)<0$.
\end{proof}

The unrestricted minimum remains open. In particular, the proposition
allows no earlier departure from the prescribed descent and no comparisons
between unfinished subtrees.

\paragraph{AI assistance.}
OpenAI Codex generated proof arguments, manuscript text and computational
checks, and assisted with literature searches and internal audits.


\clearpage
\begin{thebibliography}{9}
\bibitem{CC}
S.~Carlsson and J.~Chen.
Heap construction: Optimal in both worst and average cases?
In \emph{Algorithms and Computations} (ISAAC 1995),
Lecture Notes in Computer Science \textbf{1004}, 254--263.
Springer, 1995. \doi{10.1007/BFb0015430}.

\bibitem{EEK}
S.~Edelkamp, A.~Elmasry and J.~Katajainen.
Heap construction---50 years later.
\emph{The Computer Journal} \textbf{60}(5), 657--674 (2017).
\doi{10.1093/comjnl/bxw085}.

\bibitem{Floyd}
R.~W. Floyd.
Algorithm 245: Treesort.
\emph{Communications of the ACM} \textbf{7}(12), 701 (1964).
\doi{10.1145/355588.365103}.

\bibitem{GM}
G.~H. Gonnet and J.~I. Munro.
Heaps on heaps.
\emph{SIAM Journal on Computing} \textbf{15}(4), 964--971 (1986).
\doi{10.1137/0215068}.

\bibitem{LR}
Z.~Li and B.~A. Reed.
Heap building bounds.
In \emph{Algorithms and Data Structures} (WADS 2005),
Lecture Notes in Computer Science \textbf{3608}, 14--23.
Springer, 2005. \doi{10.1007/11534273_3}.

\bibitem{MR}
C.~J.~H. McDiarmid and B.~A. Reed.
Building heaps fast.
\emph{Journal of Algorithms} \textbf{10}(3), 352--365 (1989).
\doi{10.1016/0196-6774(89)90033-3}.
\end{thebibliography}
\end{document}